\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[letterpaper,textwidth=6.37in,textheight=9in,headsep=17pt,centering]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,microtype,tikz,needspace}
\DeclareMicrotypeSet[expansion]{manuscript}{encoding={T1,TS1},family={rm*,sf*}}
\UseMicrotypeSet[expansion]{manuscript}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{18364F}
\definecolor{sea}{HTML}{00655F}
\definecolor{steel}{HTML}{405A6C}
\definecolor{brick}{HTML}{9D431B}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\color{ink}\@title\par\end{center}}
\renewcommand{\@captionfont}{\normalfont\small}
\renewcommand{\@captionheadfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.12\baselineskip plus 4pt minus 2pt}{.62\baselineskip}%
  {\normalfont\large\scshape\centering\color{ink}}}
\makeatother
\usepackage[colorlinks,linkcolor=ink,urlcolor=sea,citecolor=sea,bookmarksnumbered,
  pdfdisplaydoctitle,pdftitle={Natural Time and Perimeter Laws for Rooted SLE on a Liouville Sphere},
  pdfauthor={Da Wu},pdfsubject={Small-noise limits, exact conditioning and reconstruction from boundary lengths},
  pdfkeywords={Liouville quantum gravity, quantum disk, large deviations, conformal welding, SLE}]{hyperref}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheoremstyle{result}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\itshape}{}{\color{ink}\bfseries}{.}{.48em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\D}{\mathbb D}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Sph}{\widehat{\C}}
\newcommand{\E}{\mathbb E}\newcommand{\PP}{\mathbb P}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\IL}{I^{\mathrm L}}

\newcommand{\kap}{\kappa}

\newcommand{\cA}{\mathcal A}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.15em #1}}
\newcommand{\contentsrow}[2]{\ref{#1}&\hyperref[#1]{#2}&\pageref{#1}\\}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\Paux}{\mathbb P_0}

\newcommand{\ol}{\overline}
\newcommand{\one}{\mathbf 1}

\newcommand{\mm}{\mathfrak m}

\newcommand{\Cont}{\operatorname{Cont}}

\title[Natural Time and Perimeter Laws for Rooted SLE]{Natural Time and Perimeter Laws for\\Rooted SLE on a Liouville Sphere}
\author{Da Wu}
\date{28 December 2026}
\keywords{Rooted SLE, natural parametrization, Loewner energy, Liouville quantum gravity, conditional large deviations, Radon transform}
\begin{document}
\begin{abstract}
Fix a root and two anchors on a sphere. An SLE loop through the root
separates the anchors and cuts an independent Liouville sphere with
fixed heavy marks. We derive four consequences of the rooted loop
and quantum length estimates of two companion manuscripts.
First, the loop large deviation principle extends to normalized
Minkowski time, with constant round speed at finite cost. Second,
sending the root to infinity gives a Crofton random line in the
small-noise limit. A three-point identity determines its law.
Third, the limiting quantum length has a density and fills a
nondegenerate interval of zero rate. One bounded statistic of that
length, measured for varying anchors, determines the classical
metric. Finally, an independent Gamma variable gives a continuous
disintegration at every positive perimeter and a conditional
large deviation principle even in arbitrarily small windows.
\end{abstract}
\maketitle

\begin{center}
\small\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{.92\linewidth}{@{}r@{\hspace{1.1em}}l@{\extracolsep{\fill}}r@{}}
\toprule
\multicolumn{2}{@{}l}{\textsc{Contents}}&\textsc{Page}\\ \midrule
\contentsrow{intro}{Introduction and Main Results}
\contentsrow{related}{Related Results and Exact Inputs}
\contentsrow{natural}{Averaging Out the Field}
\contentsrow{line}{Three Points Determine the Limiting Line Law}
\contentsrow{spectrum}{The Interval of Zero-Cost Perimeters}
\contentsrow{inverse}{Recovering the Metric From One Length Statistic}
\contentsrow{posterior}{Conditioning at an Exact Perimeter}
\contentsrow{tests}{Checks and Limitations}
&\hyperref[refs]{References}&\pageref{refs}\\
\bottomrule
\end{tabular*}
\end{center}

\section{Introduction and Main Results}\label{intro}
A small-noise rooted SLE loop can be close to many different circles.
All of them have zero Loewner energy. Which circle is selected, how
is it traversed, and what does its quantum length reveal about the
surface it cuts? These questions require more than knowledge of
the set of minimizers. We answer them for a loop with a fixed root
and two separating anchors. In particular, even when the classical
metric is unique, the perimeter has a nonconstant random limit.

\subsection{The Rooted Loop and Its Two Clocks}
Use the round sphere $\Sph$ with metric $g(z)|\dd z|^2$,
$g(z)=4/(1+|z|^2)^2$. Fix the root $0$ and distinct anchors
$a,b\ne0$. For small $\kap=\gamma^2>0$, restrict Zhan's oriented
rooted SLE loop measure at $0$ to $a$ on the left and $b$ on the
right, then normalize. Write $P_\kap^{a,b}$ for the probability.
Keep the order of traversal, using spherical uniform distance modulo
increasing reparametrization with fixed endpoints. If a finite list of
nonroot points including the anchors is labelled by side, its labels
are discrete. In the state space a labelled point may belong to
the closure of its designated side. A contact records the approach
from that side. The loops themselves are Jordan.

Write $d_\kap=1+\kap/8$. For the $d_\kap$-dimensional Minkowski
content measure of a sample let
\begin{equation}\label{natdef}
   M_\eta^g=g^{d_\kap/2}\Cont_\eta,\qquad
   \widehat M_\eta^g=M_\eta^g/M_\eta^g(\Sph).
\end{equation}
This is a chart-independent definition by conformal covariance.
The normalized natural parametrization $\eta^{\rm nat}$ spends
time $\widehat M_\eta^g(J)$ on each subarc $J$ and starts at the root.
The quantum clock uses the length assigned by an
independent ambient field. All theorems below use the precise
companion inputs in Section~\ref{related}. The notation $\IL$
means loop Loewner energy with chordal driving cost
$\frac12\int\dot W^2$ for capacity $2t$.

\begin{theorem}[Normalized Natural Time]\label{natth}
Under the rooted loop and local disk estimates of
Section~\ref{related}, the loop, the labels, $\widehat M_\eta^g$
and $\eta^{\rm nat}$ satisfy a good large deviation principle
(LDP) at speed $1/\kap$. The last two topologies are weak convergence
of measures on the sphere and the uniform metric on paths on $[0,1]$.
The rate is $\IL(\eta)$ when the measure is normalized round
arclength and the path traverses $\eta$ at constant round speed.
It is infinite elsewhere. One can also adjoin these coordinates
to the joint quantum LDP below without changing its rate.
\end{theorem}

\lead{Proof in outline.}
Averaging uncharged quantum length over the field gives natural
length up to a scalar \cite{ben,ahs,ps}. Taking expectations does
not generally preserve an LDP. In Section~\ref{natural} we first
keep finitely many field averages close to zero. Gaussian translation
shows that this restriction loses an exponentially small \emph{fraction}
of the conditional mean, uniformly near each fixed loop of finite
energy. A disk moment bound then controls the contribution of
exceptional samples. The scalar cancels in normalized time.

\lead{Consequence.}
Among paths with a given finite-energy trace and orientation, a
nonconstant speed has infinite rate in the uniform path topology.
The statement uses the same fixed root throughout. We do not
identify the absolute normalization of raw Euclidean content.

\subsection{The Sphere and the Seam}
For distinct fixed marks $p_j$, possibly including the root, take
\begin{equation}\label{charges}
 0<\chi_j<2,\qquad \delta=\sum_j\chi_j-4>0,\qquad
 \Lambda>0,\qquad 0<\kap<\min(1,\delta).
\end{equation}
Include all nonroot marks in the labelled list. The round-mean-zero
Gaussian free field (GFF) $X$ has covariance
\[
 G(z,w)=-\log|z-w|-\tfrac14(\log g(z)+\log g(w))+c_0,
 \qquad c_0=\log2-\tfrac12 .
\]
Set $S=\sum_j\chi_jG(\cdot,p_j)$,
$R_\gamma=e^{\kap c_0/2}\int e^S{:}e^{\gamma X}{:}\dd A_g$,
where the exponential is Wick ordered. The field $Y_\gamma=S+\gamma X+t$
and the loop have law proportional to
\begin{equation}\label{law}
  e^{((\delta-\kap)t-\Lambda e^t R_\gamma)/\kap}
              \dd t\,\PP_X(\dd X)\,P_\kap^{a,b}(\dd\eta).
\end{equation}
The total area is $A_\gamma=e^tR_\gamma$. The intrinsic quantum
length on the seam is $\lambda_\gamma$, with common perimeter
$\ell_\gamma=\lambda_\gamma(\Sph)$. In a flat disk boundary chart
its convention is $h^{\kap/4}\exp(U_h/2)\dd s$, with inward
semicircle average of the scaled field $U$ including the conformal
change term. See Section~\ref{related} for the joint variables.

For round-mean-zero $v\in H^1(\Sph)$ put
\begin{align}
 D(v)&=(4\pi)^{-1}\int|\nabla_gv|^2\dd A_g,\qquad
 R(v)=\int e^{S+v}\dd A_g,\nonumber\\
 \cA(v,t)&=D(v)-\delta t+\Lambda e^tR(v),\qquad
 m_*=\min_{v,t}\cA(v,t).\label{action}
\end{align}
Let $(v_*,t_*)$ denote its unique minimizer and write $Y_*=S+v_*+t_*$.
Send the root to infinity by $w=1/z$. In this plane set
\begin{equation}\label{rho}
 A=1/a,\quad B=1/b,\qquad
 \rho(w)=e^{Y_*(1/w)/2}\sqrt{g(1/w)}\,|w|^{-2}.
\end{equation}
The expression is interpreted in a regular coordinate at $w=0$.
For the unit normal $n_\theta=(\cos\theta,\sin\theta)$ set
\begin{equation}\label{radon}
 F(\theta,s)=\int_{\R}\rho(s n_\theta+u n_\theta^\perp)\dd u,
 \qquad n_\theta^\perp=(-\sin\theta,\cos\theta).
\end{equation}

\begin{theorem}[The Random Circle and Its Length]\label{lineth}
The inverted loop converges in distribution on the compactified
plane to a line $n_\theta\cdot w=s$, oriented with the half-plane
of $A$ on the left. In unoriented line coordinates its probability is
\begin{equation}\label{crofton}
 \frac{\one_{\{\min(n_\theta\cdot A,n_\theta\cdot B)<s<
                       \max(n_\theta\cdot A,n_\theta\cdot B)\}}}
             {2|A-B|}\dd s\dd\theta,\qquad 0\le\theta<\pi .
\end{equation}
The full joint variables converge in law to their classical values
on that random circle with field $Y_*$. In particular
$\ell_\gamma\Rightarrow F(\theta,s)$. The limit has a density in
weak $L^2$ and hence in $L^p$ for $1\le p<2$. Its support is a
nondegenerate compact interval in $(0,\infty)$ equal to the entire
zero set of the perimeter rate when only the two anchors are prescribed.
\end{theorem}

\lead{Proof in outline.}
Zhan already identifies the invariant line measure at $\kap=0$
\cite[Remark 4.5]{zhan}. Section~\ref{line} proves convergence
from positive $\kap$ by determining all one-point side probabilities
and excluding atoms at contacts. Section~\ref{spectrum} uses the
strict subharmonicity of the classical length density. Its parallel
line integrals are uniformly strongly convex between successive
projected poles on every bounded offset range.

\lead{Consequence.}
Every fixed open interval meeting this support has positive limiting
probability. The continuum of minimizers has a specific probability
law, with no atoms at individual lengths.

\begin{theorem}[Recovering the Classical Metric]\label{tomoth}
Keep the root, coordinate, charges and interaction fixed while varying
the two anchors. The single real number
\[
 \mathcal B(A,B)=\lim_{\gamma\downarrow0}
                   \E_{a,b}\!\left[\frac{\ell_\gamma}{1+\ell_\gamma}\right]
\]
for each distinct pair $A,B\in\R^2$ determines $\rho$, the conical
points and their orders, including a possible charge at the root.
It suffices to know the directional limits as $B$ approaches $A$.
Proposition~\ref{stable} gives an error bound at positive anchor
spacing away from the poles.
\end{theorem}

\lead{Proof in outline.}
In Section~\ref{inverse} we invert a cosine transform to recover
the line integrals and then average a signed one-dimensional kernel
to obtain the positive planar Poisson kernel. The bounded observable
avoids an assumption about convergence of unbounded moments.
The input consists solely of scalar statistics in different
two-anchor experiments. It does not contain sampled traces.

\begin{theorem}[An Exact Perimeter]\label{exact}
Let $Z_\gamma$ be the full joint state specified in Section~\ref{related}
including both clocks. Let $I$ be its rate and
$J(l)=\min_{\ell(z)=l} I(z)$ for $l>0$.
There is a strictly positive continuous density $p_\gamma(l)$ of
$\ell_\gamma$ with respect to $\dd l$, and a weakly continuous
conditional probability at every $l>0$. Locally uniformly,
\begin{equation}\label{locallimit}
          \kap\log p_\gamma(l)\longrightarrow -J(l).
\end{equation}
For every deterministic $l_\gamma\to l>0$ the conditional laws
at $l_\gamma$ obey a good LDP with rate $I-J(l)$ on $\{\ell=l\}$
and infinity elsewhere. The same rate holds on conditioning on
any Borel windows $B_\gamma$ of positive Lebesgue measure shrinking
to $l$, with
\begin{equation}\label{window}
       \kap\log\frac{\PP(\ell_\gamma\in B_\gamma)}{|B_\gamma|}
                        \longrightarrow -J(l).
\end{equation}
Here shrinking means $\sup_{r\in B_\gamma}|r-l|\to0$.
\end{theorem}

\lead{Proof in outline.}
In Section~\ref{posterior} we remove the total area and use its
exact independent Gamma law. The resulting conditional density
has a uniform upper bound at exponential scale, even when the
unit-area perimeter tends to zero or infinity.

\lead{Consequence.}
A window of width $\exp(-c/\kap)$ centered at $l$ has cost $J(l)+c$,
including when $J(l)=0$. The conditional cost is independent of
this width. Proposition~\ref{variance} also identifies the limiting
conditional area variance averaged over squared perimeters.

\section{Related Results and Exact Inputs}\label{related}
\subsection{Which Law Is Being Studied?}
The parameter $\gamma^2=\kap$ tends to zero. An LDP here bounds
$\kap\log\PP(E)$ from below in the limit inferior for open sets
and from above in the limit superior for closed sets, in each case
by minus the infimum of the rate over the set. A good rate has
compact sublevels. At a fixed $\kap$, the tube ratios studied by
Carfagnini and Wang \cite{cw} address a different limit.

\begin{center}
\small\renewcommand{\arraystretch}{1.19}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.23\linewidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Source & Sample and normalization & Conclusion used for comparison\\
\midrule
Hughes \cite[Thms.\ 1.3--1.4]{hughes} &
Two normalized circle chaoses, fixed welding normalization &
Parametrized and trace LDPs. The trace cost includes twice the
electrical thickness.\\
Fan and Tu \cite[Thms.\ 1--3]{ft} &
Unit-perimeter weight-two disk. Whole-sphere unrooted loop restricted
to a fixed annulus &
Joint disk LDP, localized stability and a Hausdorff trace LDP with
cost $\IL$.\\
Companions \cite{fixed,seam} &
Root fixed before sampling, separation of two anchors, independent
heavy sphere &
Labelled loop, fields, areas and quantum length in both charts and
on the seam.\\
This paper &
Same rooted experiment, including normalization by total natural time &
Theorems~\ref{natth}--\ref{exact}, conditional on the inputs below.\\
\bottomrule
\end{tabularx}
\end{center}

In particular, Hughes \cite[after Theorem 1.4]{hughes} points to natural
parametrization as a further problem. Our theorem addresses the
rooted separation law. There is no transfer here to the normalized
welding law of that paper. The comparison of the three laws is also
sensitive to the normalization of the M\"obius group. Rooting and
then imposing separation cannot be justified by citing only a
trace LDP on an annulus. The capacity-parametrized chordal result
of Abuzaid and Peltola \cite{ap} enters the proof of the companion
rooted LDP. The two-force-point LDP of Fan and Tu \cite{wedges}
concerns chordal traces.

The natural clock uses the content of Lawler and Rezaei \cite{lr}
and Zhan \cite{zhan}. Its representation by conditional expectation
goes back to Benoist \cite{ben}. We use the loop version of the
quantum length identity in Ang, Holden and Sun \cite{ahs}. Powell
and Sep\'ulveda \cite{ps} give a detailed analysis of one-sided
conformal content and its relation to quantum length for chordal SLE.
Zhan \cite{exp} studies exponential integrability for chordal and
two-sided whole-plane content. We need estimates uniform on the
small-noise scale near each finite-rate loop.

For the heavy sphere see Lacoin, Rhodes and Vargas
\cite[Proposition 2.5 in the preprint]{lrv}. Boundary semiclassics
and unit-area or one-sided disk normalizations are studied in
\cite{cer,unit,left}. Related perimeter kernels for insertions made
in disk charts \emph{after} cutting appear in \cite[Section 7]{disk}.
In \eqref{law} the ambient marks stay fixed as the seam moves.
Exact conditioning in Theorem~\ref{exact} is a model-specific
disintegration, in the general setting of conditional LDPs discussed
in \cite{vz}. The inversion in Theorem~\ref{tomoth} combines classical
integral geometry \cite{hilbert,radon} with the limiting line law.
The recovery of a random GFF from its realized area measure
\cite{bss} takes quite different data.

\subsection{The Joint Graph}
Here are the hypotheses from the companion manuscripts. They specify
the status of the new results independently of any priority question.

\lead{Input I.}
Theorem 1 of \cite{fixed} gives a good LDP for the labelled loop above,
of rate $\IL$. The zero-energy loops are the generalized circles
through the root \cite{wang}. Theorems 2 of \cite{fixed} and 1 of
\cite{seam}, and Corollary 15 of \cite{seam}, supply the following
joint LDP before adjoining natural time.

Retain the two disk maps $f_i:\ol\D\to\ol{\Omega_i}$, $i=+,-$,
chosen continuously by fixing three boundary values. Explicitly,
$1$ goes to the root. Use the two further points at one and two thirds
of the total drop in the integral, against round area, of distance
to the initial arc. Map the remaining cube roots there in order on
the left and in reverse order on the right. Include all closed-disk
preimages on labelled sides and their round conformal radii,
zero at contact. Keep the ambient field, its area measure
$e^t e^{\kap c_0/2}e^S{:}e^{\gamma X}{:}\dd A_g$, their two disk
representatives and the three length measures (both circles and the
seam). In the disk the field equals
$Y_\gamma\circ f_i+(2+\kap/2)\log|f_i'|_g$,
where $|f_i'|_g$ is the derivative from plane to round length.
Areas pull back from the open sides. The length pulls back from
the seam. Include the common perimeter and the two cumulative
length fractions based at 1, their inverses and the resulting
boundary matching. Measures carry weak convergence on the compact
spaces, including the boundary for disk area. The fields have the
norms of $H^{-1}(\Sph)$ and $(H^1(\D))^*$ respectively. The maps
and clocks use uniform convergence.

At finite rate use the same geometry with field $Y=S+v+t$,
area $e^Y\dd A_g$, and disk fields $Y\circ f_i+2\log|f_i'|_g$.
The circle densities with respect to arclength are
\begin{equation}\label{trace}
  \exp\!\left(\frac{\Tr(v\circ f_i+2\log|f_i'|_g)
                    +S\circ f_i+t}{2}\right).
\end{equation}
Their pushforwards agree, are diffuse and give positive mass to
every open subarc. Poles on the seam receive no atom. The rate is
\begin{equation}\label{rate}
      I=\IL(\eta)+\cA(v,t)-m_*
\end{equation}
on this graph and infinite off it. For the new natural-time
coordinates use Theorem~\ref{natth}. We call this enlarged state
$Z_\gamma$. Theorems~\ref{lineth}, \ref{tomoth} and \ref{exact}
also hold with natural time omitted.

\lead{Input II.}
For Theorem~\ref{natth} only the loop portion of Input I and
the following \emph{untilted} estimates are needed. Use the product
$\Paux=P_\kap^{a,b}\otimes\PP_X$, and let $\lambda_\gamma^0$
be intrinsic seam length for the scaled round field $\gamma X$
without insertions or constant mode. Around a fixed finite-energy
loop choose fixed finite $p,q$ strictly on opposite sides. Use new
charts $h_i$ with centers $p,q$ and $h_i(1)=0$, respectively.
These maps are continuous locally under uniform convergence of the
based Jordan loops. Put
\[
 D_\kap=\kap(G(\cdot,p)+G(\cdot,q)+G(\cdot,0)/2),\quad
 W_{\gamma,i}=(\gamma X+D_\kap)\circ h_i
                  +(2+\kap/2)\log|h_i'|_g .
\]
Write $N_{\gamma,i}$ for the length of $W_{\gamma,i}$. Thus
\begin{equation}\label{auxmap}
 e^{-D_\kap/2}(h_i)_*N_{\gamma,i}=\lambda_\gamma^0 .
\end{equation}
There is a smooth nonnegative interior test $\varphi$ of integral
one supported near the center such that, on the event $E_K$ of
the indicated sides and $|W_{\gamma,i}(\varphi)|\le K$ for both $i$,
\begin{align}
 \E_0[\one_{E_K}\lambda_\gamma^0(\Sph)^{1/\kap}]&\le e^{C_K/\kap},
                 \label{mom}\\
 \limsup_{\kap\downarrow0}\kap\log\Paux\{E_K,\,
       ((W_{\gamma,i},N_{\gamma,i}))_i\notin U\}&\le-H.
                 \label{compact}
\end{align}
In \eqref{compact}, for each $K,H<\infty$ there is a compact
$\mathcal K_{K,H}$ such that the bound holds for every open
neighborhood $U$ of this compact set. Each entry of a point of
$\mathcal K_{K,H}$ has the form $(w,e^{\Tr w/2}\dd s)$,
$w\in H^1(\D)$. Field convergence here uses a countable family of
interior tests separating distributions, containing $\varphi$.
The pair topology also includes weak convergence of the circle
measures.

For precision, \eqref{mom} is \cite[Proposition 5]{seam} at
moment parameter one. Equation \eqref{compact} is the estimate
\emph{before} the final Cauchy--Schwarz change of field law in
the proof of \cite[Lemma 7]{seam}. Indeed under the auxiliary
infinite measure on $|\langle W_i,\varphi\rangle|\le K+1$,
the bad pinned-field mass is at most
$e^{C_K/\kap}\Pi(\mathrm{bad})^{1/2}$ by that Proposition 5,
where $\Pi$ is the law of two independent pinned disk GFFs.
Lemma 6 there bounds the upper exponent of the latter probability
by minus the chosen pinned energy cutoff. The disk constants on
this event are bounded by $K+C+|\gamma Y_i(\varphi)|$ for pinned
fields $Y_i$. Gaussian tails thus allow an arbitrarily high cost
for leaving a bounded interval. Integrate the auxiliary sphere mode
over $[0,1]$ and remove it, enlarging the intervals by one.
Its density contributes at most an exponential factor with fixed
coefficient. The change of anchors has zero limiting log cost by
\cite[(2.1)]{seam}. This gives \eqref{compact} by increasing the
cutoffs. An upper bound under the heavy law alone would not justify
a reverse change of measure.

\section{Averaging Out the Field}\label{natural}
\subsection{A Relative Estimate Under Length Bias}
Working with $\Paux$, define
$Q_\gamma(\eta)=\E_X[\lambda_\gamma^0\mid\eta]$.
Let $T_j=\langle X\circ h_{i(j)},\varphi_j\rangle$ for finitely
many real smooth interior tests in the preceding charts. Write
$C_j(z)=\operatorname{Cov}_X(X(z),T_j)$ for the potential obtained
by integrating $G$ against the transported test. The notation
denotes a covariance kernel integral, not a pointwise GFF value.

\begin{lemma}[Averaging and Local Size Bias]\label{palm}
For $P_\kap^{a,b}$-almost every loop,
$Q_\gamma=c_\kap M_\eta^g$ for a deterministic
$0<c_\kap<\infty$. For any fixed $\xi>0$ put
$B=\{\max_j|\gamma T_j|\le\xi\}$. Near each fixed loop with
the chosen auxiliary centers strictly on their sides, for small
$\kap$ one has the measure inequalities
\begin{equation}\label{rel}
  (1-Ce^{-c/\kap})Q_\gamma
       \le\E_X[\one_B\lambda_\gamma^0\mid\eta]\le Q_\gamma,
 \qquad \PP_X(B^c\mid\eta)\le Ce^{-c/\kap}.
\end{equation}
Here $c,C>0$ may depend on the neighborhood and the fixed tests.
\end{lemma}
\begin{proof}
We explain the transfer to a fixed root. The unrooted loop length
identity \cite[Lemma 3.6 and the construction preceding Lemma 3.7]{ahs},
using \cite[\S3.2]{ben}, identifies intrinsic quantum length, up
to a deterministic unit, with ambient chaos on the Euclidean
$d_\kap$-content. It also gives finite content energy with kernel
$|z-w|^{-d_\kap+\epsilon}$ on compact patches for $0<\epsilon<d_\kap$.
These assertions hold for almost every unrooted loop and almost
every independent whole-plane GFF. An additive constant changes
the two sides by the same factor. The circle-mean and round-mean
gauges for the GFF differ by such a random constant in the same
coupling, and changing the deterministic background multiplies
both lengths by its ordinary exponential on each compact patch.
Equivalently recenter the whole-plane field by subtracting its
round mean. Thus in the round gauge the planar approximation,
up to the same deterministic unit, is
\begin{equation}\label{ambient}
   r^{\kap/8}e^{\gamma X_r(z)/2}
             g(z)^{(2+\kap/2)/4}\Cont_\eta(\dd z)
\end{equation}
with planar circle average $X_r$. The assertion is intrinsic to
the unmarked loop. Choosing a boundary basepoint afterwards does
not change its measure.

Zhan's identity \cite[Theorem 4.2, (4.6)]{zhan} marks the
unrooted measure by \emph{ordinary} content and disintegrates it
as the rooted law times planar area at the root. Hence both
assertions hold for almost every root with the independent field
still unweighted. Rotations of the round sphere transport such a
root to the prescribed one, by rooted covariance, round Gaussian
invariance and content covariance \cite[Lemma 2.6 and Theorem 4.1]{zhan}.
This argument concerns identities of measures. Equivalently, on
each compact chart the Wick approximation is independent of the
smooth coordinate chosen, by the mixed second moment below and
the content Jacobian. Restrict now to the two anchor sides.
There is no insertion from the root in this step.

On a compact patch the variance is
$\log(1/r)-\frac12\log g(z)+c_0+o(1)$ uniformly. Taking the mean
in \eqref{ambient} gives the power
$(2+\kap/2)/4-\kap/16=d_\kap/2$ of $g$, with $e^{\kap c_0/8}$
absorbed into $c_\kap$. For passage to the limit the mixed Wick
second moments are bounded by $C|z-w|^{-\kap/4}$ on the patch.
Indeed, average the logarithm first over the larger circle at
nearby points and compare distances at separated points. The
same bound holds in smooth alternate coordinates by the uniform
linear small-ball mass bound of a smooth scaled arc. The finite
content energy applies since $\kap/4<d_\kap$.
Off the diagonal the mixed kernels converge pointwise, which
gives $L^2$ convergence on bounded continuous tests for a fixed
admissible loop. A finite chart partition gives the asserted
conditional mean on the sphere. The mean is finite and nonzero
almost surely. It is diffuse and has full support, also by the
corresponding properties of intrinsic length.

For bounded continuous $b$, Gaussian translation before taking the
limit gives
\begin{equation}\label{bias}
 \E_X[b(\gamma T)\lambda_\gamma^0(\dd z)\mid\eta]
   =Q_\gamma(\dd z)\,
       \E_X[b(\gamma T+\tfrac{\kap}2 C(z))\mid\eta].
\end{equation}
The covariance potentials converge continuously on a neighborhood
of the seam since the test images are compactly inside the sides.
Equality of finite joint measures then extends the identity to
bounded Borel $b$. Locally in the loop the transported tests have
uniformly bounded densities supported a fixed positive distance
from the seam. This follows from interior convergence of the maps
and their nonvanishing derivatives. The variances of $T_j$ and
the seam potentials are therefore uniformly bounded. The shift
in \eqref{bias} is less than $\xi/2$ in each coordinate for
sufficiently small $\kap$. Apply the Gaussian tail bound and the
finite union bound with and without this shift.
\end{proof}

\subsection{From Interior Tests to Arclength}
At a finite-energy loop $\eta_0$, $2\log|h_i'|_g\in H^1(\D)$
by \cite[Theorem 8.1]{wang} in a bounded plane chart and finite
area of the image. The two measures
\[
           (h_i)_*\!\left(e^{\Tr\log|h_i'|_g}\dd s\right)
\]
equal round arclength $s_{\eta_0}$.
For detail, the holomorphic logarithm of the plane derivative
has finite Dirichlet integral and hence belongs to $H^1$ by
Poincar\'e with the mean fixed on an interior disk. Its radial
boundary values converge in $H^{1/2}$ by the Taylor coefficient
formula for the Dirichlet integral. The exponentials converge
in $L^1$ since $H^{1/2}$ balls on the circle have uniform exponential
integrability of every fixed linear order. One proof is the
$L^k$ estimate $C\sqrt k$ times the Sobolev norm, by
Hausdorff--Young and H\"older on Fourier coefficients.
The angular derivatives of the radial maps thus converge in
$L^1$, while the maps converge uniformly. This gives an absolutely
continuous boundary parametrization with the asserted speed.
Multiplying by the smooth round factor and using injectivity gives
the claim.

Let $d_{\rm BL}$ denote the supremum of measure differences on
real functions of supremum norm and Lipschitz constant both at
most one. It metrizes weak convergence here and controls the
total mass difference.

\begin{lemma}[A Local Estimate for the Conditional Mean]\label{localQ}
For every finite-energy $\eta_0$, $e>0$ and $L<\infty$ there
is a neighborhood $O$ of $\eta_0$ such that
\begin{equation}\label{superQ}
 \limsup_{\kap\downarrow0}\kap\log P_\kap^{a,b}
 \{\eta\in O,\ d_{\rm BL}(Q_\gamma(\eta),s_{\eta_0})>e\}\le-L .
\end{equation}
\end{lemma}
\begin{proof}
Fix $H>L+1$ and a small tolerance $\epsilon>0$. Choose centers
strictly on either side of $\eta_0$. On a neighborhood of $\eta_0$
the deterministic parts of $W_{\gamma,i}(\varphi)$ are uniformly
bounded. Indeed $D_\kap\circ h_i$ tends to zero on compact
interior tests by local distortion and integrability of a logarithm.
Choose $K$ so that the two Gaussian parts bounded in absolute value
by 1 suffice for $E_K$. Take the compact set of \eqref{compact}
at this $K,H$.

There exist a finite list of interior tests including $\varphi$
on each side, a threshold $0<\xi\le1$, a smaller neighborhood
$O$, and a neighborhood $U$ of $\mathcal K_{K,H}$, such that
on $\{\eta\in O\}\cap B$, membership of the two auxiliary pairs
in $U$ implies
\begin{equation}\label{epsmean}
                  d_{\rm BL}(\lambda_\gamma^0,s_{\eta_0})\le\epsilon
\end{equation}
for all small $\kap$. To verify this, otherwise take the first
$n$ tests, $\xi=1/n$, neighborhoods of radii $1/n$ and
$\kap<1/n$ witnessing failure. Compactness gives a subsequential
limit on the auxiliary graph. Its fields on all interior tests
are $2\log|h_i'|_g$ at $\eta_0$. Their $H^1$ traces determine
the measures uniquely. The pushed measures converge to round
arclength by the preceding calculation. In \eqref{auxmap} the
correction is uniformly bounded and tends to one uniformly away
from $0,p,q$. Those points carry no limiting mass. Removing small
closed balls and using weak convergence therefore preserves the
limit, a contradiction.

Write $D$ for the event $\{\eta\in O\}\cap B$ on which
\eqref{epsmean} fails. It is contained in $E_K$ and has upper
exponent at most $-H$ by \eqref{compact}. Crucially, by
\eqref{mom} and H\"older,
\[
 \E_0[\one_D\lambda_\gamma^0(\Sph)]
   \le e^{C_K}\Paux(D)^{1-\kap}.
\]
Thus the upper exponent of
$\E_0[\one_D(1+\lambda_\gamma^0(\Sph))]$ is at most $-H$.
By Markov's inequality, outside a set of loops of upper exponent
at most $-H$, the same expectation conditional on $\eta$ is at
most $\epsilon$. For such a loop in $O$, write
$T_\gamma=\E_X[\one_B\lambda_\gamma^0\mid\eta]$ and $m=s_{\eta_0}(\Sph)$.
Testing against the unit Lipschitz ball and splitting $B$ at $D$ gives
\[
 d_{\rm BL}(T_\gamma,s_{\eta_0})
 \le 2\epsilon+m(\epsilon+Ce^{-c/\kap}).
\]
By \eqref{rel}, $Q_\gamma(\Sph)\le
T_\gamma(\Sph)/(1-Ce^{-c/\kap})$ and
$d_{\rm BL}(Q_\gamma,T_\gamma)\le Ce^{-c/\kap}Q_\gamma(\Sph)$.
The mass bound is now uniform on the good loops. Choose
$\epsilon$ small in terms of $m,e$ and take $\kap$ small.
This proves \eqref{superQ}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{natth}]
We spell out the graph argument to avoid assuming deterministic
continuity of content. For any product neighborhood of a graph
point $(\eta_0,s_{\eta_0})$ choose $L>\IL(\eta_0)$ and shrink
the loop neighborhood by \eqref{superQ}. Subtract its bad probability
in the loop lower bound. This gives the joint lower bound.
On $\{\IL\le K\}$ the arclength assignment is continuous. Indeed
use \eqref{superQ} with $L>K$ at a given point. Another point of
this sublevel in $O$ whose arclength lies strictly outside the
closed tolerance ball would violate the joint lower bound there.
Thus the graph sublevels are compact. For a closed set disjoint
from the graph through height $K$, take product neighborhoods
avoiding it at each such point and shrink their loop neighborhoods
using \eqref{superQ} with $L>K$. Finitely many cover the loop
sublevel. The complement costs at least $K$ by the original upper
bound. The errors inside cost at least $L$. Increasing $K$ proves
the upper bound. This works also with the full quantum base
since the law of $\eta$ is unchanged and $\IL\le I$. We have
in fact adjoined the calibrated measure $Q_\gamma$ with limiting
measure $s_\eta$.

Normalization is continuous at every finite-rate measure, whose
mass is positive. The resulting measure is exactly
$\widehat M_\eta^g$ by Lemma~\ref{palm}. To recover a path,
pull the probability back by the continuous boundary chart on
the left. For a convergent sequence of these charts and measures
any subsequential limit of the pullbacks pushes to the prescribed
limit. Injectivity gives uniqueness. Diffuseness gives uniform
convergence of the cumulative functions, and full support gives
uniform convergence of their inverses. Composition with the
boundary chart is continuous there. The contraction argument
at finite-rate points proves the claim.
\end{proof}

\section{Three Points Determine the Limiting Line Law}\label{line}
\subsection{An Exact Identity at Positive Noise}
Use the inverted coordinate $w=1/z$ throughout this section.
Write $C+$ for the event that $C$ is on the side of $A$. Set
$\alpha=2-d_\kap=1-\kap/8$.

\begin{proposition}[Three-Point Separation]\label{three}
For every $C\in\R^2$ distinct from $A,B$,
\begin{equation}\label{prob}
 P_\kap^{a,b}(C+)=\frac12
  \left(1+\frac{|B-C|^\alpha-|A-C|^\alpha}{|A-B|^\alpha}\right).
\end{equation}
\end{proposition}
\begin{proof}
The rooted measure $\mm_\infty$ after inversion, up to one global
constant, is translation and rotation invariant. Under dilation by
$r$ its pushforward is $r^{d_\kap-2}\mm_\infty$ by
\cite[Theorem 4.1]{zhan}. Hence the mass of $U$ on the left,
$V$ on the right is $c_\kap'|U-V|^\alpha$ with
$0<c_\kap'<\infty$. Indeed the inverse dilation acts on the
event when taking a pushforward. Each additional fixed point is
missed almost surely, by zero planar area of the trace, translation
invariance and Tonelli. Write $D_{UV}$ for the indicator of
separation without orientation. Then
$(D_{AB}+D_{BC}-D_{AC})/2$ is the indicator that $B$ is the
isolated point. Integrate this identity. All three integrals are
finite, and by reversal half the isolated mass has $A,C$ on the
left. Divide by the oriented separating mass for $A,B$.
\end{proof}

\subsection{Weak Convergence of the Whole Experiment}
\begin{proof}[Proof of the line-law assertion of Theorem~\ref{lineth}]
The good loop LDP implies concentration on every neighborhood of
the compact zero set. In particular along any sequence
$\kap\downarrow0$ there is a weakly convergent subsequence
supported in the limit on lines weakly separating $A,B$ after
inversion. To see the subsequence assertion directly, approximate
by a nearest point in a finite $1/n$-net of the compact zero set
with deterministic tie breaking. The approximation error tends
to zero in probability along the sequence, and the approximants
take values in that compact set.

No subsequential limit charges the set of lines through a given
finite $C$, including either anchor. For each coordinate vector
$e_j$ use the pair $C\pm h e_j$. Strict separation is open in
the loop topology and its probability before the limit is at most
$2(2h/|A-B|)^\alpha$, by the same mass ratio as in
Proposition~\ref{three}. The open-set inequality for weak
convergence gives the corresponding upper bound with exponent one
for the limiting probability. Every line through $C$ separates at
least one of these two pairs. Send $h$ to zero. Thus side probabilities
pass to the limit in \eqref{prob}.

The proposed law \eqref{crofton} is a probability since
$\int_0^\pi |n_\theta\cdot(A-B)|\dd\theta=2|A-B|$.
Its side probabilities agree with \eqref{prob} at $\alpha=1$,
by integrating the same indicator identity against $\dd s\dd\theta$.
For uniqueness, take similarity coordinates $A=(0,0)$, $B=(1,0)$.
Every strictly separating line is $x=U+Vy$ with $0<U<1$ and
$V$ finite. The probabilities for $(x,y)$ give every tail of
$U+Vy$. They determine the joint characteristic function of
$(U,V)$ off the axis where its first argument vanishes, and there
by continuity. This proves uniqueness. In particular
\begin{equation}\label{UV}
 U\sim\mathrm{Unif}(0,1),\qquad
 V\sim\frac{\dd v}{2(1+v^2)^{3/2}},\qquad U,V\ \text{independent},
\end{equation}
by the change of variables $U=s/\cos\theta$, $V=-\tan\theta$.
Orientation is fixed by the two anchors.

For the full state use the same compact approximation with the
joint rate. The minimizer of $\cA$ is unique because the Dirichlet
term is strictly convex on the mean-zero space and the exponential
integral is strictly convex in the constant for fixed $v$.
Existence is part of Input I. Every limiting line misses each
fixed nonroot mark almost surely. Hence its labels, geometry,
fields, areas, clocks and measures are fixed by the line and
$Y_*$. This determines the entire limit law. Formula \eqref{trace}
on a circle gives ordinary metric length, equal to \eqref{radon}
after inversion. The possible root pole is integrable as shown
below.
\end{proof}

\subsection{A Direct Check Without the Loop LDP}
Here is a second route to the concentration on circles used in
the preceding proof. It makes the trace limit independent of both
companion LDPs. We spell out the cutoff argument because a
zero-energy characterization alone gives no probability weights.

\begin{lemma}[Direct Concentration on Circles]\label{cut}
For every $\epsilon>0$ the $P_\kap^{a,b}$-probability of being
farther than $\epsilon$ from the family of based, oriented round
circles through the root tends to zero. One may restrict the
family to circles of spherical diameter at least a fixed positive
constant depending on $a,b$.
\end{lemma}
\begin{proof}
Use the original chart with root zero. Almost every loop avoids
infinity. Stop at the first initial arc of logarithmic capacity
$r$ in length units, with exterior map $\Psi(z)=rz+O(1)$
from $|z|>1$. Use the rooted measure normalized on loops reaching
this cutoff, with no side condition yet. As in
\cite[Lemmas 3--5]{fixed}, the two exterior preimages of the tip
and root have arguments $\lambda,\lambda-x$ of joint law
\begin{equation}\label{entrance}
      \frac{\dd\lambda}{2\pi}\,\frac{\sin(x/2)}4\dd x,
                         \qquad 0<x<2\pi .
\end{equation}
In fact \cite[(4.10), (4.19), (4.28) and proof of
Theorem 4.1(vi)]{zhan} gives the stopped density relative to
whole-plane $\mathrm{SLE}_\kap(2)$ proportional at fixed $r$
to $|2\sin(x/2)|^{1-8/\kap}$. The stationary angular density
of the latter process is proportional to $\sin(x/2)^{8/\kap}$
by its gap diffusion with variance rate $\kap$ and drift
$2\cot(x/2)$. The powers cancel and rotation invariance supplies
the uniform angle. The remainder is a chordal SLE in the exterior,
by the rooted Markov property.

The stopped arc is in the closed disk of radius $4r$ by Koebe's
quarter theorem applied to $1/\Psi(1/z)$. Since $\Psi$ extends
continuously to the unit circle, the maximum principle gives
$|\Psi(z)-rz|\le 5r$ throughout the exterior. Thus the original
loop is within $10r$ in spherical uniform path distance of the
remaining exterior chord rescaled by $r$. Match the initial arc
to a pause at its tip, approximating the pause by increasing time
changes. The same capacity bound applied to the filled loop
shows every separating loop reaches the cutoff for small $r$,
up to null sets.

At fixed $r$ and fixed distinct endpoints the rescaled random
chord tends in probability to the corresponding hyperbolic geodesic
in the exterior of $|z|\le r$. This follows by inversion from the
full chordal LDP \cite[Corollary 1.3]{ap}, since the unique zero
driver generates that geodesic. Integrate the error probabilities
against the fixed law \eqref{entrance} by bounded convergence.
No estimate uniform in colliding endpoints is needed.

Every such geodesic lies on a circle or line orthogonal to
$|z|=r$. Complete it by the missing arc inside the disk. Start
at an interior point of the missing arc and translate this point
to zero, applying the same translation to the entire circle.
The resulting based circle is within $6r$ of the geodesic by
matching the missing pieces to endpoint pauses and using that
spherical distance is bounded by twice planar distance. This
argument includes antipodal endpoints and a line through infinity.

For clarity, the probability of strict anchor separation in this
cutoff experiment has positive limit inferior for each sufficiently
small fixed $r$. Choose a strictly separating oriented finite circle
through the root with center $z_0\ne0$, possible by inversion.
For $r<|z_0|$ the circle of center $z_0$ and radius
$\sqrt{|z_0|^2-r^2}$ meets $|z|=r$ orthogonally. Its exterior
arc with the chosen direction converges as $r\downarrow0$ to
that based circle in the uniform path distance. For small fixed
$r$ the same approximation with a slightly larger tolerance
holds on an open set of endpoint pairs. Choose the tolerance
and $10r$ within a strict side-stability neighborhood of the
circle. By \eqref{entrance} and chordal convergence, the
probability of this neighborhood of loops is bounded below by a
positive constant depending on $r$. Consequently the preceding
chord error still tends to zero after conditioning on separation.
Take $16r<\epsilon$ first and then $\kap\downarrow0$.
Separating loops have diameter bounded away from zero, since a
sufficiently small ball about the root leaves the two anchors in
its connected complement. The approximating circles can therefore
be required to have at least half that diameter bound.
\end{proof}

The latter family of circles is compact. Indeed its oriented
plane sections of the unit sphere through the root have unit
normal in a closed subset of the sphere avoiding tangency.
The resulting oriented circles with the given starting point
vary continuously. The compact approximation, no-contact argument
and uniqueness in the proof of Theorem~\ref{lineth} now give
\eqref{crofton} using Lemma~\ref{cut} and Proposition~\ref{three}
alone. The full quantum conclusion still needs the field and
length estimates.

\subsection{A Polynomially Rare Contact}
An event of zero large deviation cost may nevertheless select a
unique circle and have vanishing probability. The next example
gives the leading constant and the transverse scale explicitly.
Figure~\ref{geomfig} compares the exact law with that limit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(0,0)}]
\fill[sea!7] (-.12,0)--(1.31,0)--(3.07,2.96)--(-.12,2.96)--cycle;
\draw[ink,thick] (0,1.05)--(4.36,1.05);
\draw[sea,very thick] (1.31,0)--(3.07,2.96);
\draw[-{Latex[length=1.8mm]},sea,thick] (2.19,1.48)--(2.92,1.045);
\node[steel,right] at (2.85,1.36) {$n_\theta$};
\fill[ink] (.34,1.05) circle (1.9pt);
\fill[ink] (4.02,1.05) circle (1.9pt);
\fill[brick] (1.9343,1.05) circle (2pt);
\node[below] at (.34,.99) {$A$};
\node[below] at (4.02,.99) {$B$};
\node[below right,brick] at (1.9343,1.05) {$U$};
\node[sea,align=center] at (1.23,2.33) {side of $A$};
\node[ink] at (2.13,-.46) {A separating line};
\end{scope}
\begin{scope}[shift={(7.6,.07)},x=1cm,y=4cm]
\foreach \v in {.2,.4,.6}{
 \draw[steel!24] (-2.17,\v)--(2.17,\v);
 \node[left,steel,font=\scriptsize] at (-2.17,\v) {$\v$};}
\draw[-{Latex[length=1.55mm]},steel] (-2.17,0)--(2.48,0);
\draw[-{Latex[length=1.55mm]},steel] (-2.17,0)--(-2.17,.746);
\foreach \v in {-2,-1,0,1,2}{
 \draw[steel] (\v,.012)--(\v,-.012);
 \node[below,font=\scriptsize] at (\v,-.006) {$\v$};}
\draw[sea,very thick,domain=-2.1:2.1,samples=65] plot (\x,{ln(2)/8+(\x*\x)/8});
\draw[brick,thick,dashed] plot[smooth] coordinates {(-2.1,0.487237) (-2.0,0.458673) (-1.9,0.430264) (-1.8,0.402104) (-1.7,0.374296) (-1.6,0.346953) (-1.5,0.320196) (-1.4,0.294154) (-1.3,0.268965) (-1.2,0.244774) (-1.1,0.221731) (-1.0,0.199991) (-0.9,0.179711) (-0.8,0.161045) (-0.7,0.144146) (-0.6,0.129160) (-0.5,0.116223) (-0.4,0.105456) (-0.3,0.096966) (-0.2,0.090838) (-0.1,0.087136) (0.0,0.085897) (0.1,0.087136) (0.2,0.090838) (0.3,0.096966) (0.4,0.105456) (0.5,0.116223) (0.6,0.129160) (0.7,0.144146) (0.8,0.161045) (0.9,0.179711) (1.0,0.199991) (1.1,0.221731) (1.2,0.244774) (1.3,0.268965) (1.4,0.294154) (1.5,0.320196) (1.6,0.346953) (1.7,0.374296) (1.8,0.402104) (1.9,0.430264) (2.0,0.458673) (2.1,0.487237)};
\node[ink,font=\scriptsize] at (0,.69) {$P_\kappa^{a,b}(C+)/\kappa$};
\draw[sea,very thick] (-.95,.54)--(-.52,.54);
\node[anchor=west,sea,font=\scriptsize] at (-.5,.54) {limit};
\draw[brick,thick,dashed] (-.95,.43)--(-.52,.43);
\node[anchor=west,brick,font=\scriptsize] at (-.5,.43) {$\kappa=0.2$};
\node[ink] at (0,-.157) {Scaled displacement $y/\sqrt\kappa$};
\end{scope}
\end{tikzpicture}
\caption{Left, a sample line after inversion, in coordinates with
$A=(0,0)$ and $B=(1,0)$. The intercept $U$ is uniform.
Right, the exact formula \eqref{prob} for $C=(2,y)$ and its
limit \eqref{contact} on the scale $y=z\sqrt\kap$. The limiting
parabola is $(\log2+z^2)/8$.}
\label{geomfig}
\end{figure}

\begin{cor}[Collinear Anchors and a Moving Third Point]\label{entropy}
In similarity coordinates take $A=(0,0)$, $B=(1,0)$ and
$C=(1+x,y)$, $x>0$. Keep the law of the surface fixed and use
$C$ only as a side probe. As $(\kap,y)\to(0,0)$,
\begin{align}
 P_\kap^{a,b}(C+)
 &=\frac{\kap}{16}\big[(1+x)\log(1+x)-x\log x\big]
   +\frac{y^2}{4x(1+x)}
   +O(\kap^2+\kap y^2+y^4).\label{contact}
\end{align}
The error is uniform for $x$ in compact subsets of $(0,\infty)$.
The bracket equals $(1+x)$ times the binary entropy of $1/(1+x)$
in nats. For any fixed $x>0$ and $y=y_\kap\to0$, conditioning
on $C+$ selects the line through $A,B$ as an unoriented trace.
The limiting perimeter is its classical length.
\end{cor}
\begin{proof}
Substitute $\sqrt{x^2+y^2}$ and $\sqrt{(1+x)^2+y^2}$ into
\eqref{prob} and expand jointly in $\kap$ and $y^2$.
The second derivatives are uniformly bounded on the stated
sets. Both leading coefficients are positive. The conditioning
event thus has probability at least $c_x\kap$ for small $\kap$.
Dividing exponential upper bounds by this probability leaves
concentration on the zero set. At a limiting line the two
outer points lie weakly on one side and their strict convex
combination $B$ lies weakly on the other. The affine signed
distance must vanish at all three points. For moving probes,
membership on a strict side is stable under simultaneous convergence
of loops and points. Thus any sequence approaching the compact
zero set subject to the events has only the indicated trace
and perimeter as possible limits. This proves the assertion
without choosing an orientation at the limiting contacts.
\end{proof}

\section{The Interval of Zero-Cost Perimeters}\label{spectrum}
\subsection{The Classical Length Density}
In \eqref{rho} let $\chi_0$ denote the charge at the root,
with value zero if it is unmarked. Write $q_j=1/p_j$ for the
finite images of nonroot marks.

\begin{lemma}[Liouville Equation and Line Integrals]\label{pde}
The function $\rho$ is smooth and positive off the $q_j$. There
\begin{equation}\label{lap}
 \Delta\log\rho=\pi\Lambda\rho^2,\qquad
 \Delta\rho=\pi\Lambda\rho^3+\rho|\nabla\log\rho|^2 ,
\end{equation}
where $\Delta=\partial_1^2+\partial_2^2$. Near $q_j$,
$\rho(w)\asymp |w-q_j|^{-\chi_j/2}$, while at infinity
$\rho(w)\asymp |w|^{-2+\chi_0/2}$. The line integrals $F$
are positive, bounded and continuous on the entire line space.
\end{lemma}
\begin{proof}
Variation of $t$ gives $\Lambda e^{t_*}R(v_*)=\delta$.
Mean-zero variation of $v$ gives
$\Delta_g v_*=2\pi\Lambda e^{Y_*}-\delta/2$.
The derivatives against smooth variations follow by dominated
convergence. The right side belongs to some $L^p$, $p>1$,
by $\chi_j<2$, H\"older and exponential integrability of fixed
linear multiples of an $H^1$ function on the sphere. Elliptic
regularity gives $v_*\in W^{2,p}$, hence continuity, and
bootstrapping gives smoothness off the marks. Since
$\Delta_g G(\cdot,p)=1/2-2\pi\delta_p$ in the area convention,
$\Delta_gY_*=2+2\pi\Lambda e^{Y_*}$ off the marks.
The contribution of $\frac12\log g$ in a plane chart has
Laplacian $-g$. The two constant-curvature terms cancel,
giving \eqref{lap} by conformal change of variables.
Continuity of the regular part gives the stated powers.

Uniformly on lines, a ball of radius $r$ at a finite pole contributes
at most $C r^{1-\chi_j/2}$ for small $r$, by projecting onto the
line and bounding by a centered one-dimensional singularity.
For $|w|>R$ large use dyadic shells and the bound $O(2^kR)$
on line length inside $|w|\le2^{k+1}R$. The tail is
$O(R^{-1+\chi_0/2})$. Removing the balls and this tail by smooth
cutoffs approximates $F$ uniformly by continuous line integrals
of smooth compactly supported functions. Boundedness, continuity
and positivity follow.
\end{proof}

\begin{lemma}[Strict Convexity Between Projected Poles]\label{conv}
For any $T<\infty$ there is $c_T>0$ such that in $(-T,T)$
away from $s=n_\theta\cdot q_j$,
\begin{equation}\label{strong}
                   \partial_s^2 F(\theta,s)\ge c_T
\end{equation}
in distributions for every $\theta$.
\end{lemma}
\begin{proof}
Fix $\theta$ and a nonnegative smooth test $\phi$ supported
in that punctured interval. In the orthonormal coordinates
$w=s n_\theta+u n_\theta^\perp$ take
$\psi_R(u)=\psi(u/R)$ with $0\le\psi\le1$ smooth, compactly
supported and one on $[-1,1]$. Integration by parts gives
\[
 \iint\rho\,\phi''\psi_R\dd s\dd u
  =\iint\Delta\rho\,\phi\psi_R\dd s\dd u
                    -\iint\rho\,\phi\psi_R''\dd s\dd u.
\]
The last term tends to zero, bounded by
$C R^{-2}\|F\|_\infty\|\phi\|_1$.
For $R>1$ restrict the nonnegative first term to $|u|\le1$
and use \eqref{lap}. The infimum $m_T$ of $\rho$ on
$|w|\le T+1$ off the poles is positive, by compactness and
blowup there. Thus $c_T=2\pi\Lambda m_T^3$ works. Dominated
convergence on the left completes the proof. No boundary
derivative estimate at infinity is required.
\end{proof}

\subsection{The Law Has a Density}
\begin{proof}[Proof of the remaining assertions of Theorem~\ref{lineth}]
Choose $T>\max(|A|,|B|)+1$. For each $\theta$, cut the allowed
offset interval at the finitely many projections of the poles.
There are at most $1+\#\{q_j\}$ open pieces. The exceptional
offsets have zero Lebesgue measure even if several projections
coincide. On each piece $f(s)=F(\theta,s)$ is strongly convex in
the sense that $f(s)-c_Ts^2/2$ is convex. This follows from
\eqref{strong} by convolution on compact subintervals and
continuity.

For a Borel set $E$ of finite Lebesgue measure and $b_0>0$,
the set of offsets in one piece with right derivative between
$-b_0$ and $b_0$ has length at most $2b_0/c_T$ by monotonicity
of $f'_+(s)-c_Ts$. On each of the two remaining intervals
the inverse is $1/b_0$-Lipschitz, by the secant inequalities for
convex functions. Consequently
\begin{equation}\label{layer}
     |\{s:f(s)\in E\}|\le 2b_0/c_T+2|E|/b_0
\end{equation}
on that piece. Optimize in $b_0$ and integrate against
\eqref{crofton}, using a limit if $|E|=0$. There is a finite
constant $C$ such that
$\PP\{F(\theta,s)\in E\}\le C|E|^{1/2}$.
In particular a density $p$ exists. Applying the bound to
$\{p>t\}$ gives $|\{p>t\}|\le C^2/t^2$, the weak $L^2$
assertion. Bounded support gives the remaining integrability.

All unoriented weak separators are the image of the compact
connected cylinder
\[
 (\theta,u)\in(\R/\pi\mathbb Z)\times[0,1]\longmapsto
 \{w:n_\theta\cdot w=n_\theta\cdot((1-u)A+uB)\}.
\]
Its entire image is the support of the unoriented law, since
the density in these parameters is
$|n_\theta\cdot(B-A)|/(2|A-B|)$ and only one angular direction
has zero weight. The continuous image by $F$ is thus a compact
interval $[l_-,l_+]$, $l_->0$. Any direction with a nontrivial
offset interval contains a nonempty open piece in \eqref{strong},
so $l_-<l_+$. All weakly separating lines can be oriented and
labelled consistently with the anchors, including the line
containing both. Since the rate is good, zero marginal rate is
equivalent to attainment at a zero of \eqref{rate}. This proves
the support claim with the other labels free.
\end{proof}

\begin{cor}[Where an Upper Endpoint Can Occur]\label{maxline}
Every maximizing line passes through an anchor or a finite pole
$q_j$. Thus one can find $l_+$ by maximizing over finitely
many one-parameter families of lines, each passing through a specified
point and meeting the closed anchor segment.
\end{cor}
\begin{proof}
A line avoiding all listed points lies in the interior of a
nontrivial offset piece at its angle. Strict convexity there
precludes a maximum. If the allowed interval degenerates,
the line contains both anchors.
\end{proof}

\section{Recovering the Metric From One Length Statistic}\label{inverse}
\subsection{Directional Data}
Theorem~\ref{lineth} gives the observation
\begin{equation}\label{meas}
 \mathcal B(A,B)=\frac{1}{2|A-B|}
       \int_0^\pi\int_{\min(n_\theta\cdot A,n_\theta\cdot B)}
                          ^{\max(n_\theta\cdot A,n_\theta\cdot B)}
                 b(F(\theta,s))\dd s\dd\theta,\qquad b(t)=\frac{t}{1+t}.
\end{equation}
In particular $2|A-B|\mathcal B(A,B)$ is the measure of lines
crossing the segment for the positive weight $b(F)$ on line
space. This is a Crofton distance in the sense of Hilbert's
fourth problem \cite{hilbert}. Positivity and symmetry are immediate.
The triangle inequality follows because a line separating two points
must separate one of them from any third point off that line.
For a third point between the first two there is equality.

\begin{proof}[Proof of Theorem~\ref{tomoth}]
First fix $x\in\R^2$. Let $m_x(\phi)$ be the limit of
$\mathcal B(x,x+h n_\phi)$ as $h\downarrow0$. By continuity
and bounded convergence in \eqref{meas},
\begin{equation}\label{cosine}
 m_x(\phi)=\tfrac12\int_0^\pi |\cos(\phi-\theta)|\,
                 b(F(\theta,n_\theta\cdot x))\dd\theta .
\end{equation}
The integrand after the cosine factor is $\pi$-periodic.
On the circle of period $\pi$,
$(\partial_\phi^2+1)|\cos\phi|=2\delta_{\pi/2}$, by the jump
in the derivative. Hence
\begin{equation}\label{recover}
   b(F(\theta,n_\theta\cdot x))=m_x''(\theta+\pi/2)+m_x(\theta+\pi/2).
\end{equation}
The equality first holds in distributions and then pointwise,
since the right-hand side of the differential equation is
continuous, giving $m_x\in C^2$. Put $x=s n_\theta$ and use
$b^{-1}(u)=u/(1-u)$ to recover every line integral.
We take the small-noise limit before the anchor gap tends to zero.

\lead{A regularized inverse.}
A global $L^1(\R^2)$ assumption on $\rho$ would fail even with
a smooth root. We give an elementary version of filtered
backprojection \cite{radon} which uses only the line bounds
in Lemma~\ref{pde}. For $\epsilon>0$ let
\begin{equation}\label{kdef}
   k_\epsilon(t)=
       \frac{\epsilon^2-t^2}{2\pi(\epsilon^2+t^2)^2},
 \qquad
   P_\epsilon(w)=\frac{\epsilon}{2\pi(\epsilon^2+|w|^2)^{3/2}}.
\end{equation}
The reconstruction at a regular point $x$ is
\begin{equation}\label{recon}
 \rho(x)=\lim_{\epsilon\downarrow0}
   \frac1\pi\int_0^\pi\int_{\R}
     k_\epsilon(s-n_\theta\cdot x)\,F(\theta,s)\dd s\dd\theta .
\end{equation}
Indeed the angular average of $k_\epsilon(n_\theta\cdot w)$
is $P_\epsilon(w)$. The average of
$\epsilon/(\epsilon^2+|w|^2\cos^2\theta)$ is
$(\epsilon^2+|w|^2)^{-1/2}$ by the tangent substitution.
Differentiate in $\epsilon$ and multiply by $-1/(2\pi)$.
Fubini is justified before taking the signed average by
$\|F\|_\infty\|k_\epsilon\|_1<\infty$. Substitution of
\eqref{radon} thus yields $(P_\epsilon*\rho)(x)$.
The radial kernel has integral one. Inside a small ball use
continuity at $x$. Outside it the error tends to zero by the
bound $C\epsilon|w-x|^{-3}$, local integrability at each
pole and decay at infinity. This proves \eqref{recon}.

The finite singular points are the points of divergence of these
regularized values, by positivity and the local power bounds
(use $|w-q_j|\le\epsilon$ for the lower bound). Their orders and
the order at the root are
\[
 \chi_j=2\lim_{w\to q_j}\frac{\log\rho(w)}{\log(1/|w-q_j|)},
 \qquad
 \chi_0=2\lim_{|w|\to\infty}
             \frac{\log(|w|^2\rho(w))}{\log |w|}.
\]
Equation \eqref{rho} then gives the classical metric in the
original fixed coordinate. Even $\Lambda$ follows from
\eqref{lap} when length units are fixed.
\end{proof}

\begin{cor}[Identifiability From a Countable Family]\label{count}
It suffices to know $\mathcal B(A,B)$ for distinct rational point
pairs in the inverted plane.
\end{cor}
\begin{proof}
Equation \eqref{meas} is continuous off the diagonal by bounded
convergence. Extend from the dense set and apply Theorem~\ref{tomoth}.
\end{proof}

\subsection{A Stability Estimate at Positive Anchor Spacing}
The inverse uses two differentiations in angle. For a fixed
classical surface one can regularize these differentiations and
the signed filter at different scales. This gives a quantitative
statement about errors in the limiting data.

\begin{proposition}[Recovering the Density With Noisy Data]\label{stable}
Suppose $\chi_j\le2(1-\beta)$ at every nonroot pole for some
known $0<\beta<1$. Fix a compact $K$ in the inverted plane away
from those poles. Given bounded measurable data with
\[
   |\widehat m_x(\phi)-\mathcal B(x,x+\tau n_\phi)|\le e
                   \qquad(x\in\R^2,\ \phi\in\R),
\]
there is an explicit estimate $\widehat\rho$ with
\begin{equation}\label{stabrate}
 \sup_K|\widehat\rho-\rho|\le C_K(e+\tau^\beta)^{\beta/(4+2\beta)}
\end{equation}
for sufficiently small $e+\tau^\beta>0$, $\tau>0$. The constants
can depend on the surface. This is a deterministic bound for
full directional data. The estimator differentiates a smooth
kernel and integrates it against the readings.
\end{proposition}
\begin{proof}
We first justify two uniform moduli, for $|v|\le h<1/4$,
\begin{align}
 |F(\theta,s+v)-F(\theta,s)|&\le C h^\beta,\nonumber\\
 |F(\theta+v,s\cos v)-F(\theta,s)|&\le C h^\beta .
 \label{moduli}
\end{align}
Near a pole of exponent $a_j=\chi_j/2$ we have
$|\nabla\rho|\le C|w-q_j|^{-1-a_j}$, and at infinity
$|\nabla\rho|\le C |w|^{-3+\chi_0/2}$.
To verify the first bound, on a disk of radius $r/4$ centered
at distance $r$ from $q_j$ use the interior gradient estimate
for $\log\rho+a_j\log r$ in rescaled coordinates. The function
is bounded and its rescaled Laplacian is $O(r^{2-2a_j})$
by \eqref{lap}. The estimate follows by the Poisson representation
on a disk, since the gradient of the Green kernel at the center
is integrable. Invert about the root and use the same reasoning
there to obtain the bound at infinity.

Match the line integrands by keeping $u$ fixed in \eqref{radon}.
In the first comparison the displacement is at most $h$. In
the second it is at most $C h\sqrt{s^2+u^2}$. In a fixed bounded
region, the portions with either matched point within $C_1h$
of a pole contribute $O(h^{1-a_j})$ by the line bound in
Lemma~\ref{pde}, enlarging the ball for the matched point.
Outside these balls, on an annulus of radius $R\ge C_1h$ about
that pole the mean value bound gives an integral at most
$C h R^{-1-a_j}R$. Choose $C_1$ large relative to the displacement
constant so intermediate distances are comparable. Sum in dyadic
$R$ and use $0<a_j\le1-\beta$. In the far region each matched
segment stays at comparable radius for small $h$. The smooth
tail contributes $O(h)$ uniformly by the integrable line bound
for $|w|^{-2+\chi_0/2}$. This proves \eqref{moduli}.

By \eqref{meas} and the first modulus,
$\|\widehat m-m\|_\infty\le C(e+\tau^\beta)$.
Average the two readings at $\phi$ and $\phi+\pi$ for $0\le\phi<\pi$
and extend periodically with period $\pi$. Convolve in angle with a smooth nonnegative
unit-mass kernel of width $h$ on this circle. Apply
$\partial_\phi^2+1$ to the convolution at $x=s n_\theta$,
$\phi=\theta+\pi/2$. Moving the derivatives onto the kernel costs
at most $C h^{-2}$ in $L^1$. By \eqref{recover} and the second
modulus the resulting estimate of $b(F(\theta,s))$ has uniform
error at most
\[
                   C\big((e+\tau^\beta)h^{-2}+h^\beta\big).
\]
Take $h=(e+\tau^\beta)^{1/(2+\beta)}$. Clip the estimate to
$[0,1-h]$ before applying $b^{-1}$. Since the true $F$ is bounded,
its transform is bounded away from 1, and for sufficiently small
$h$ the inverse only uses a fixed compact subinterval of $[0,1)$.
Thus $\|\widehat F-F\|_\infty\le C h^\beta$.

Use \eqref{recon} at scale $\epsilon$ with $\widehat F$ in place
of $F$. The error from the data is at most $C h^\beta/\epsilon$
by the $L^1$ norm of $k_\epsilon$. The error of the exact Poisson
average on $K$ is $O_K(\epsilon)$. Indeed inside a fixed small
ball the linear term integrates to zero by symmetry and the
quadratic remainder costs $O_K(\epsilon)$. Outside use the same
integrable bound as in the proof of Theorem~\ref{tomoth},
uniformly for $x\in K$. Set $\epsilon=h^{\beta/2}$.
\end{proof}

\section{Conditioning at an Exact Perimeter}\label{posterior}
\subsection{Separating the Gamma Variable}
For $a_0>0$ let $\mathcal S_{a_0}$ act on the full state by adding
$\log a_0$ to each field, multiplying each area by $a_0$ and
each quantum length by $\sqrt{a_0}$. Leave the geometry, natural
time and normalized clocks unchanged. This is continuous jointly
in the state and $a_0$. Write
\[
      X_\gamma^\circ=\mathcal S_{1/A_\gamma} Z_\gamma,\qquad
      r(x)=\text{perimeter of a unit-area state }x.
\]
This $X_\gamma^\circ$ denotes a tuple, distinct from the GFF $X$.

\begin{lemma}[Scale and Shape]\label{scale}
The random state $X_\gamma^\circ$ is independent of $A_\gamma$.
The latter is Gamma with shape $s_\gamma=\delta/\kap-1$
and rate $b_\gamma=\Lambda/\kap$. On the finite-rate unit-area
graph, indexed by the labelled loop and $v$, the good rate for
$X_\gamma^\circ$ is
\begin{equation}\label{shape}
 K(x)=\IL(\eta)+D(v)+\delta\log R(v)
                -\min_w\{D(w)+\delta\log R(w)\}.
\end{equation}
The full rate splits exactly as
\begin{equation}\label{split}
 I(\mathcal S_u x)=K(x)+H(u),\qquad
       H(u)=\Lambda u-\delta-\delta\log(\Lambda u/\delta).
\end{equation}
\end{lemma}
\begin{proof}
For fixed $X,\eta$ use $u=e^t R_\gamma$ in \eqref{law}.
Since $\dd t=\dd u/u$, the unnormalized law is
\[
     R_\gamma^{-s_\gamma}\PP_X(\dd X)P_\kap^{a,b}(\dd\eta)
                          \,u^{s_\gamma-1}e^{-b_\gamma u}\dd u .
\]
After removing area, $t-\log u=-\log R_\gamma$ and every
remaining random coordinate is determined by $X,\eta$.
This proves the independence, including natural time.
The normalization by area is continuous at every finite-rate
point, whose total area is strictly positive. The graph also has
strictly positive perimeter. Restricting the state space to these
positive masses preserves the LDP, since taking relative closed
sets to their closures adds only points of infinite rate.
Apply contraction. At a classical unit-area state the constant
is $-\log R(v)$. Substituting $t=\log(u/R(v))$ into \eqref{rate}
and minimizing in $u$ at $\delta/\Lambda$ proves \eqref{shape}
and \eqref{split}.
\end{proof}

\begin{lemma}[A Uniform Likelihood Bound]\label{weight}
Given $X_\gamma^\circ=x$, the density of $\ell_\gamma$ on
$(0,\infty)$ is
\begin{equation}\label{kern}
   k_\gamma(l,x)=
     \frac{2 b_\gamma^{s_\gamma}}{l\Gamma(s_\gamma)}
      \left(\frac{l}{r(x)}\right)^{2s_\gamma}
       \exp\!\left[-b_\gamma\left(\frac{l}{r(x)}\right)^2\right].
\end{equation}
For $l,r(x)$ in compact subsets of $(0,\infty)$,
$\kap\log k_\gamma(l,x)\to-H((l/r(x))^2)$ uniformly.
For any compact $D\subset(0,\infty)$,
\begin{equation}\label{glob}
        \sup_{l\in D,\ r(x)>0} k_\gamma(l,x)
                                   \le C_D\kap^{-1/2}
\end{equation}
for small $\kap$.
\end{lemma}
\begin{proof}
In the area density use $u=(l/r(x))^2$ and $\dd u/\dd l=2u/l$.
The factor $u^{s_\gamma}e^{-b_\gamma u}$ is maximized at
$u=s_\gamma/b_\gamma$. Thus the maximum density at fixed $l$
over all $r>0$ is
\[
 \frac{2s_\gamma^{s_\gamma}e^{-s_\gamma}}{l\Gamma(s_\gamma)}
                  \sim\frac{2}{l}\sqrt{\frac{s_\gamma}{2\pi}} .
\]
Stirling's formula gives both conclusions, since
$\kap s_\gamma\to\delta$ and $s_\gamma/b_\gamma\to\delta/\Lambda$.
\end{proof}

\subsection{Point Conditioning and Shrinking Windows}
\begin{proof}[Proof of Theorem~\ref{exact}]
Let $\mu_\gamma$ be the law of $X_\gamma^\circ$. For $l>0$ set
\begin{equation}\label{poster}
 \begin{split}
 \Psi_l(x)&=\mathcal S_{(l/r(x))^2}x,\\
 p_\gamma(l)&=\int k_\gamma(l,x)\dd\mu_\gamma(x),\\
 \mathcal Q_{\gamma,l}(f)&=
   \frac{\int f(\Psi_l(x))k_\gamma(l,x)\dd\mu_\gamma(x)}{p_\gamma(l)} .
 \end{split}
\end{equation}
Here $f$ can be any bounded Borel function. The change of variables
in Lemma~\ref{weight} verifies disintegration against $\dd l$.
The density is finite, strictly positive and continuous. For
bounded continuous $f$ the conditional expectation is continuous
by local domination in $l$, also at fixed $\gamma$ by the exact
maximum above. This specifies the kernel even at individual
probability-zero values of $l$.

Fix $l_\gamma\to l>0$. The finite measures with weights
$k_\gamma(l_\gamma,x)$ relative to $\mu_\gamma$, sent through
$\Psi_{l_\gamma}$, have unnormalized upper and lower bounds
with cost
\begin{equation}\label{var}
       K(x)+H((l/r(x))^2)\qquad\text{at }\Psi_l(x).
\end{equation}
We give the argument for moving $l_\gamma$. For an open target
containing $\Psi_l(x)$, choose a base neighborhood of a finite-cost
$x$ with $r$ in a compact positive interval, mapped inside the
target for all nearby lengths. By continuity and Lemma~\ref{weight}
the lower bound on the weight loses at most an arbitrary tolerance
from its limiting exponent at $x$. Apply the base lower bound.

For a closed target, let $D_0$ be strictly below the infimum of
\eqref{var} over its preimages. Choose $L>\max(0,D_0)$ and cover
the compact sublevel $\{K\le L\}$. At each point $x$ whose
image misses the target, use an open neighborhood mapped off
it for all nearby lengths. For a point mapping into the target,
choose $\epsilon_x>0$ with
$K(x)+H((l/r(x))^2)>D_0+3\epsilon_x$. By lower semicontinuity
take a neighborhood with $K\ge K(x)-\epsilon_x$ on its closure.
Shrink it so that $r$ stays in a compact positive interval and
the upper weight exponent is at most
$-H((l/r(x))^2)+2\epsilon_x$ for all sufficiently small $\kap$.
Use the closed-set bound on that closure. Take a finite subcover
and apply \eqref{glob} and the base upper bound on the complement,
with cost at least $L$. This gives exponent at most $-D_0$.
The argument also covers an infinite infimum.

Taking the whole space gives the limit of $\kap\log p_\gamma(l_\gamma)$
as $-J(l)$ by \eqref{split}. The minimum is attained by goodness
and is finite by scaling a single finite-cost point. The function
$J$ is continuous. Lower semicontinuity follows from contraction,
and for the reverse inequality keep a minimizing shape fixed while
changing $l$. The sequential formula for any $l_\gamma\to l$
therefore gives the local uniformity in \eqref{locallimit}.
Subtracting the normalizer gives the asserted rate. Goodness follows
by restriction to the closed fiber and translation of the rate.

On a shrinking window the same open lower and closed upper bounds
for the kernels hold uniformly in the lengths in that window.
Otherwise one can select a violating sequence tending to $l$.
The conditional probability of the window experiment is a mixture
of these kernels with normalized mixing density $p_\gamma$ there.
This proves the same LDP regardless of the window volume.
Integrating the locally uniform density exponent gives
\eqref{window}. No division of an unspecified joint LDP error by
a vanishing window probability occurs.
\end{proof}

\subsection{A Constraint on Optimal Areas}
\begin{cor}[Ordering and Possible Coexistence]\label{coexist}
For $u>0$ the function
$G_0(u)=J(\sqrt u)+\delta\log u$ is concave and increasing.
If $0<l_1<l_2$, then every optimal unit-area perimeter at $l_1$
is at most every optimal unit-area perimeter at $l_2$.
Except at a countable set of lengths, all minimizing configurations
at length $l$ have the same total area
\begin{equation}\label{eos}
                    A_{\rm opt}(l)=\frac{\delta+lJ'(l)/2}{\Lambda}.
\end{equation}
At each such $l$, the conditional area concentrates exponentially
at this value. The conclusion about area holds everywhere in the
zero interval with value $\delta/\Lambda$.
\end{cor}
\begin{proof}
Equations \eqref{split} and \eqref{var} give
\[
 G_0(u)=\inf_x\big\{
    K(x)+2\delta\log r(x)-\delta-\delta\log(\Lambda/\delta)
                         +\Lambda u/r(x)^2\big\}.
\]
It is an infimum of affine functions with positive slopes and
attained minima. Comparing the two active affine functions at any
two arguments shows their slopes are nonincreasing. Strict increase
also follows by using a minimizer at the larger argument. A finite
concave function on an interval has at most countably many
nondifferentiability points, by monotonicity of its one-sided
derivatives. At a differentiability point every active slope
equals $G_0'(u)$. Multiply by $u/\Lambda$ and put $u=l^2$
to obtain \eqref{eos}. Goodness of the conditional rate gives
a positive gap outside every fixed neighborhood of the common
area. At $J=0$ the two nonnegative terms in \eqref{split} must
vanish separately. This argument includes both endpoints.
\end{proof}

\subsection{Conditional Area Fluctuations}
There is a finite-noise identity behind the preceding concavity.
It also detects when several optimal areas occur. In this subsection
$u$ is squared perimeter. Write $\E_{\gamma,u}$ and
$\operatorname{Var}_{\gamma,u}$ for the kernel of \eqref{poster}
at $l=\sqrt u$, and put
\[
   G_\gamma(u)=-\kap\log p_\gamma(\sqrt u)
                    +(\delta-3\kap/2)\log u .
\]

\begin{proposition}[Area Variance and Corners]\label{variance}
The functions $G_\gamma$ are smooth and concave on $(0,\infty)$,
and converge locally uniformly to $G_0$. We have
\begin{equation}\label{response}
 G_\gamma'(u)=\frac{\Lambda}{u}\E_{\gamma,u} A_\gamma,\qquad
 -G_\gamma''(u)=\frac{\Lambda^2}{\kap u^2}
                    \operatorname{Var}_{\gamma,u}(A_\gamma).
\end{equation}
At each differentiability point of $G_0$ the conditional mean
area converges to \eqref{eos}. The locally finite measures satisfy
\begin{equation}\label{weakvar}
  \frac{\operatorname{Var}_{\gamma,u}(A_\gamma)}{\kap}\dd u
       \ \longrightarrow\ \frac{u^2}{\Lambda^2}(-G_0'')
\end{equation}
against continuous compactly supported tests in $(0,\infty)$,
with distributional second derivative on the right.
On $(l_-^2,l_+^2)$ the limiting measure is
$(\delta/\Lambda^2)\dd u$. At any $u>0$ its mass at the singleton
$\{u\}$ is
\[
 \frac{u}{\Lambda}\big(A_{\max}(\sqrt u)-A_{\min}(\sqrt u)\big),
\]
where the extrema run over optimal areas. Thus a corner occurs
exactly when distinct areas minimize the cost at that perimeter.
\end{proposition}
\begin{proof}
By \eqref{kern}, up to an additive constant independent of $u$,
\[
 G_\gamma(u)=-\kap\log\int r(x)^{-2s_\gamma}
                  e^{-b_\gamma u/r(x)^2}\dd\mu_\gamma(x).
\]
Indeed the power outside this integral in $p_\gamma(\sqrt u)$
is $s_\gamma-1/2$. At fixed $\gamma$ all derivatives of the
integrand are bounded in $r>0$ locally uniformly in $u>0$,
by exponential decay at $r=0$ and $s_\gamma>0$ at infinity.
The first two logarithmic derivatives give \eqref{response}
since $A_\gamma=u/r(x)^2$ on the fiber.

Local uniform convergence follows from \eqref{locallimit}.
Concavity bounds each first derivative between the two adjacent
secant slopes. Pass to the limit and then shrink the secants at
a differentiability point. This proves the mean assertion without
assuming uniform integrability. For the second derivatives,
integrate twice by parts on smooth compactly supported tests.
The measures $-G_\gamma''\dd u$ are positive, so testing with
a smooth majorant of a compact set bounds their masses there.
Uniform approximation extends convergence to continuous tests.
Multiply by $u^2/\Lambda^2$ to get \eqref{weakvar}. On the
open zero interval differentiate $\delta\log u$.

Finally the right derivative of $G_0$ is the smallest active
slope $\Lambda/r(x)^2$ in Corollary~\ref{coexist}, and the
left derivative is the largest. For the first equality, the
right secant is at most every slope active at $u$, and at least
any slope active at the right endpoint of the secant. The latter
minimizers have uniformly bounded $K$ by \eqref{var}, continuity
of $J$ and $H\ge0$. A subsequence tends to a minimizer at $u$
by compactness and lower semicontinuity. Its slope converges
by continuity of $r$. Reverse the inequalities on the left.
The jump of the derivative is therefore
$\Lambda(A_{\max}-A_{\min})/u$. This is the atom of $-G_0''$
before weighting in \eqref{weakvar}.
\end{proof}

Equation \eqref{weakvar} controls variance averaged over squared
perimeters. It gives neither a pointwise variance asymptotic nor
a central limit theorem. The corner criterion allows the possibility
that all optimal areas are unique.

\section{Checks and Limitations}\label{tests}
\subsection{Normalization and Curvature}
In \eqref{UV} a third point $(u,0)$, $0<u<1$, is left with
limiting probability $1-u$, as both the uniform intersection law
and \eqref{prob} require. At $x=1,y=0$ in \eqref{contact}, the
exact probability is $1-2^{-\kap/8}$, with leading term
$\kap\log2/8$. This is a different scale from exponential decay.

For a check of \eqref{recover}, a constant angular signal $c$ gives
$m_x=c$ since the integral of the absolute cosine over a half-turn
is 2. For \eqref{recon} take $\rho(w)=(1+|w|^2)^{-1}$.
Then $F(\theta,s)=\pi/\sqrt{1+s^2}$ for all angles. Its
angular average against \eqref{kdef} converges at the origin
to 1. This test density violates \eqref{lap}, since
$\Delta\log\rho=-4\rho^2$. Indeed its $F$ has negative
second derivative at zero. Thus the convexity step uses the sign
of curvature in the marked sphere model.

A variable equal to $e^{2/\kap^2}$ with probability $e^{-1/\kap^2}$
and zero otherwise is superexponentially close to zero at speed
$1/\kap$, yet its mean diverges. The proof for natural time uses
both \eqref{mom} and the relative estimate \eqref{rel}.

\subsection{Conditioning and Nonuniqueness}

Continuity of a joint LDP graph alone also does not give
Theorem~\ref{exact}. A conditional law at a single value of a
continuous variable can be modified arbitrarily there. The kernel
\eqref{poster} is selected by continuity and obeys the moving
bounds. Even in the scale calculation, uniqueness of the optimal
area requires an argument. Take a separate two-shape example
with $\Lambda=\delta=1$, equal shape costs and unit-area lengths
1 and 2. The two costs are $H(u)$ and $H(u/4)$, $u=l^2$.
They cross at $u=4\log4/3$ with different areas. This example
shows the limitation of concavity alone. It does not establish
coexistence for the surface in \eqref{law}.

\subsection{Scope}
The joint results use the companion inputs of Section~\ref{related}.
Proposition~\ref{stable} controls errors in the limiting experiments.
Rates in $\gamma$ or sample size and the small-$\kap$ asymptotics
of the absolute Euclidean-content conversion factor remain open here.

\Needspace{15\baselineskip}
\begingroup
\raggedright

\endgroup
\end{document}